\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\revA}{c524318612b8071d306eb9f92f4b71931c20d18fa49c69538d865a0ed0c28152}
\newcommand{\revB}{661d36e0e9a1c190f2379dc69ef4ff10aa6e4196b51013eeb5bfdaa1c0cc1bac}

\newcommand{\N}{\mathbb N}
\newcommand{\B}{\{0,1\}}
\newcommand{\card}[1]{\##1}
\newcommand{\nxt}{\mathrm{next}}
\newcommand{\out}{\mathrm{out}}

\title{Half-radius search for 3-SAT with exact query counts for every oracle and a weaker promise}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Half-radius search for 3-SAT with exact query counts}

\hypersetup{
  pdftitle={Half-radius search for 3-SAT with exact query counts for every oracle and a weaker promise},
  pdfauthor={Yifeng Li},
  pdfsubject={There is an adaptive oracle algorithm for 3-SAT whose queries and output are computed in polynomial time by Turing machines and which, for every oracle and every CNF, asks an exactly determined number of queries, at most 8n(n+3)\textasciicircum 2 when all variable indices lie below n, a bound attained up to 8(2k+3)(n+3)\textasciicircum 2+n whenever n+3=2\textasciicircum k with k>=4, and outputs only satisfying assignments. It outputs one on every satisfiable exact-3 CNF whenever the oracle answers each satisfiable exact-3 CNF on N variables, at most floor(sqrt(floor(N/2))) of them outside its backbone, within Hamming distance floor(N/2) of a satisfying assignment. The theorem is proved in Lean 4.},
  pdfkeywords={3-SAT, Hamming approximation, oracle algorithms, backbone, Turing machines, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
There is an adaptive oracle algorithm for 3-SAT whose queries and output are computed in polynomial
time by Turing machines and which, for every oracle and every CNF, asks an exactly determined number
of queries, at most $8n(n+3)^2$ when all variable indices lie below $n$, a bound attained up to
$8(2k+3)(n+3)^2+n$ whenever $n+3=2^k$ with $k\ge4$, and outputs only satisfying assignments. It outputs one on every satisfiable
exact-3 CNF whenever the oracle answers each satisfiable exact-3 CNF on $N$ variables, at most
$\lfloor\sqrt{\lfloor N/2\rfloor}\rfloor$ of them outside its backbone, within Hamming distance
$\lfloor N/2\rfloor$ of a satisfying assignment. The theorem is proved in Lean~4.
\end{abstract}


This note registers the theorems of batches \texttt{B0015} and \texttt{B0125} of
\cite{clarelab2026math}. The theorem \texttt{R0300} of \texttt{B0125}, printed below, replaces the
theorem \texttt{R0047} of \texttt{B0015}, which asks the oracle for radius $\lfloor N/2\rfloor$ on all
satisfiable exact-3 formulas on the variables $0,\dots,N-1$ and bounds the queries and answer lengths by an unspecified polynomial.
The theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

\emph{Formulas.} A literal is a pair $(i,b)\in\N\times\B$, a clause a finite list of literals and a
CNF a finite list of clauses. An assignment $a\colon\N\to\B$ satisfies $(i,b)$ if $a(i)=b$, and it
satisfies a CNF $G$ if every clause of $G$ contains a literal that it satisfies; $G$ is satisfiable if
some assignment satisfies it. We write $v(G)$ for one more than the largest variable index occurring
in $G$, and $v(G)=0$ if there is none. A CNF $G$ is \emph{exact-3 on $n$} if every clause of $G$ has
exactly three literals, with pairwise distinct variable indices, all below $n$; it is exact-3 if it is
exact-3 on some $n$. The \emph{backbone} of a satisfiable $G$ is the set of indices $i$ with
$a(i)=a'(i)$ for all assignments $a,a'$ that satisfy $G$. A word is a finite list of bits; a word $w$
is read as the assignment whose value at $i$ is the $i$th bit of $w$, and $0$ beyond its length. A
vector $x\in\B^N$ satisfies $G$ if its extension by $0$ does.

\emph{Encodings.} A list $(k_1,\dots,k_r)$ of natural numbers has the unary encoding
$1^{k_1}0\,1^{k_2}0\cdots1^{k_r}0$. A clause $((i_1,b_1),\dots,(i_s,b_s))$ is serialised as
$(s,i_1,b_1,\dots,i_s,b_s)$, a CNF $(c_1,\dots,c_r)$ as $r$ followed by the serialisations of
$c_1,\dots,c_r$, a word $w$ as its length followed by its bits, a list of $t$ words as $t$ followed by
their serialisations, an absent value as $(0)$ and a present value $z$ as $1$ followed by the
serialisation of $z$. We write $L(G)$ for the length of the unary encoding of the serialisation of $G$.

\emph{Oracles and algorithms.} An oracle is a map $g$ from pairs of a CNF and a natural number to
$\B$; its answer to a query $q$, a CNF, is the word $g(q,0)\,g(q,1)\cdots g(q,v(q)-1)$. An adaptive
oracle algorithm consists of a polynomial $p$ with coefficients in $\N$ and maps $\nxt$ and $\out$
that send a CNF $G$ and a list of words to a CNF or nothing and to a word or nothing. It runs in
polynomial time if there are maps $F_1,F_2$ on words, each computable in polynomial time by a
multi-stack Turing machine of Mathlib (\texttt{Turing.TM2ComputableInPolyTime}, with words encoded as
lists of bits), such that for every $G$ and every list $Y$ of words, $F_1$ sends the unary encoding of
the serialisation of $G$ followed by that of $Y$ to the unary encoding of the serialisation of
$\nxt(G,Y)$, and $F_2$ does the same for $\out(G,Y)$. Given an oracle $g$ and a CNF $G$, let
$Y_0=()$, let $Y_{k+1}=Y_k$ if $\nxt(G,Y_k)$ is absent, and let $Y_{k+1}$ be $Y_k$ followed by the
answer of $g$ to $\nxt(G,Y_k)$ otherwise. The transcript is $T=Y_{p(L(G))}$, its length is the
number of queries, and $\out(G,T)$ is the output.

For $n\in\N$ let $e(n)=\lfloor\log_2(n+3)\rfloor+1$ and $m(n)=2^{e(n)}$, the least power of two
above $n+3$, let $N(n)=n+1+4m(n)+2m(n)^2$, and let $c(n)=0$ if $n\le2e(n)$ and
$c(n)=(n-2e(n)-1)(2m(n)^2-1)+1$ otherwise. A map $\rho\colon\N\to\N$ is \emph{admissible} if
$2\rho(N(n))+n+3<N(n)+m(n)$ for every $n\in\N$.

\begin{theorem}[Half-radius search for 3-SAT with exact query counts for every oracle and a weaker promise]\label{thm:main}
There is an adaptive oracle algorithm that runs in polynomial time, with $p(X)=16(X+3)^3$, with the
following properties.
\begin{enumerate}
\item For every oracle $g$ and every CNF $G$, with $v=v(G)$ and transcript $T$: $T$ has exactly $c(v)$
  answers; $Y_k=T$ for every $k\ge c(v)$; $\nxt(G,T)$ is absent; every answer in $T$ has exactly
  $N(v)$ bits; if $\out(G,T)$ is a word $w$, then $w$ satisfies $G$; and for every $n\in\N$ such that
  all variable indices of $G$ lie below $n$, $T$ has at most $8n(n+3)^2$ answers, each with at most
  $8(n+3)^2+9n+25$ bits.
\item For all $k,n\in\N$ with $k\ge4$ and $n+3=2^k$ there is a CNF $G$ whose variable indices all lie
  below $n$ such that for every oracle the transcript $T$ of $G$ satisfies
  \[
    8n(n+3)^2\le\card T+8(2k+3)(n+3)^2+n
  \]
  and every answer in $T$ has exactly $8(n+3)^2+9n+25$ bits.
\item The map $N\mapsto\lfloor N/2\rfloor$ is admissible.
\item Let $\rho$ be admissible and let $g$ be an oracle such that for every $N\in\N$ and every
  satisfiable CNF $G$ that is exact-3 on $N$, has $\{0,\dots,N-1\}$ as its set of variable indices and
  has at most $\lfloor\sqrt{\lfloor N/2\rfloor}\rfloor$ of the indices $0,\dots,N-1$ outside its
  backbone, some $x\in\B^N$ that satisfies $G$ has Hamming distance at most $\rho(N)$ from
  $(g(G,0),\dots,g(G,N-1))$. Then for every exact-3 CNF $G$ the output $\out(G,T)$ is present if and
  only if $G$ is satisfiable.
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

Sheldon and Young ask how hard it is to find, for a satisfiable 3-SAT formula, an assignment at
Hamming distance at most $n/2$ from a satisfying assignment \cite[Section~6, p.~700]{SheldonYoung2013};
their Theorem~4.2 (p.~696) shows that an $(n/2-n^{\varepsilon})$-Hamming-approximation algorithm for
the natural verifier of 3-SAT, for a fixed $\varepsilon>0$, implies P${}={}$NP. For ordinary 3-SAT,
Koch \cite[Theorem~1]{Koch2026}, Ren \cite[Theorem~1]{Ren2026} and Mizohata
\cite[Theorem~1]{Mizohata2026fixedv1} state that deterministic polynomial-time algorithms returning,
for every satisfiable formula on $N$ variables, a word within Hamming distance
$\lfloor N/2+c\sqrt{N\log N}\rfloor$ of a satisfying assignment for some absolute $c>0$, within
$N/2+c\sqrt N$ for a fixed $0\le c<1/2$, and within $\lfloor N/2+\kappa\sqrt{N\log_2N}\rfloor$ for a
fixed $\kappa\ge0$ and all sufficiently large $N$, respectively, exist if and only if P${}={}$NP.
Campbell \cite[Theorem~1]{Campbell2026prefix} gives an alternative proof of the deterministic
half-distance case of \cite{Campbell2026}: if a fixed polynomially clocked deterministic machine
answers every satisfiable query of a restricted class of formulas with three distinct variables in
each clause (an odd number of variables, pairwise distinct signed clauses up to order, each variable
in three to seven clauses with both signs, and an incidence graph that stays connected after deleting
any variable) within Hamming distance $\lfloor N/2\rfloor$ of a satisfying
assignment, then a polynomially clocked deterministic machine finds a satisfying assignment or reports
unsatisfiability for every CNF of width at most three, with at most $nM$ calls for $n$ variables and
$c$ clauses, where $M=2^{41+4\lceil\log_2(n+c+1)\rceil}$ (Sections~2 and~5, pp.~2 and~5), and
Section~6 describes its Lean verification for a two-tape machine. New in \cref{thm:main} are the
promise, required only on formulas with at most $\lfloor\sqrt{\lfloor N/2\rfloor}\rfloor$ variables
outside the backbone and at every admissible radius, the exact number of queries and of answer bits
for every oracle and every CNF, with the cubic bound of (a) and the instances of (b).

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directories \path{batches/B0015} and
\path{batches/B0125} of \cite{clarelab2026math}, last changed at the commits
\href{https://github.com/clareLab/math/tree/\revA/batches/B0015}{\texttt{\revA}} and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0125}{\texttt{\revB}}. The file
\path{batches/B0015/B0015/Statements/Main.lean} defines formulas, encodings, oracle answers and
adaptive oracle algorithms as \texttt{B0015.Statements.CNF}, \texttt{encCNF}, \texttt{reply},
\texttt{Adaptive}, \texttt{Adaptive.Poly} and \texttt{Adaptive.transcript}, and the statement of
\texttt{R0047} as \texttt{B0015.Statements.HalfRadiusSearch}; the file
\path{batches/B0015/B0015/Verify.lean} proves it as the theorem \texttt{B0015.R0047}, which
depends on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The file
\path{batches/B0125/B0125/Statements/Main.lean} defines $N(n)$, $c(n)$, admissibility and the
promise of \cref{thm:main}(d) as \texttt{B0125.Statements.querySize}, \texttt{queryCount},
\texttt{Admissible} and \texttt{RadiusOnSmallNonBackbone}, and the statement of \cref{thm:main} as
the proposition \texttt{B0125.Statements.HalfRadiusSearchEveryOracle}. The file
\path{batches/B0125/B0125/Verify.lean} proves it as the theorem \texttt{B0125.R0300} and prints its
axioms. The directory \path{batches/B0125/B0015} holds unchanged copies of the files of batch
\texttt{B0015} on which the proofs depend. Both batches are built with Lean~4 version~4.36.0 and
Mathlib at commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, commits c5243186 and 661d36e0},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@article{SheldonYoung2013,
  author  = {Sheldon, Daniel and Young, Neal E.},
  title   = {Hamming Approximation of {NP} Witnesses},
  journal = {Theory of Computing},
  volume  = {9},
  number  = {22},
  pages   = {685--702},
  year    = {2013},
  doi     = {10.4086/toc.2013.v009a022}
}

@misc{Koch2026,
  author       = {Koch, Bennet Luis},
  title        = {{Deterministic Hamming approximation of satisfying assignments for 3-SAT}},
  howpublished = {Zenodo preprint, version 1.0},
  date         = {2026-12-07},
  doi          = {10.5281/zenodo.24950996}
}

@misc{Ren2026,
  author       = {Ren, Jiachen},
  title        = {{Hamming Approximation for 3-SAT at and Beyond Half Distance}},
  howpublished = {Zenodo preprint},
  date         = {2026-12-15},
  doi          = {10.5281/zenodo.25249046}
}

@misc{Mizohata2026fixedv1,
  author       = {Mizohata, Eiichi},
  title        = {{Hamming approximation of 3-SAT witnesses for every fixed coefficient}},
  howpublished = {Zenodo preprint, version 1.0},
  date         = {2026-12-17},
  doi          = {10.5281/zenodo.25312338}
}

@misc{Campbell2026,
  author       = {Campbell, Joshua},
  title        = {{Approximating satisfying assignments beyond half}},
  howpublished = {Zenodo preprint, version 1},
  date         = {2026-12-17},
  doi          = {10.5281/zenodo.25358027}
}

@misc{Campbell2026prefix,
  author       = {Campbell, Joshua},
  title        = {{Prefix deletion at half Hamming distance for restricted 3-SAT}},
  howpublished = {Zenodo preprint, version 1},
  date         = {2026-12-19},
  doi          = {10.5281/zenodo.25421885}
}

\end{document}